\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{booktabs,lmodern,amsmath,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,bookmarksdepth=2,pdflang={en}]{hyperref}
\newcommand{\Zp}{\mathbb Z_p}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Independent researcher, Colombia}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\address{Independent researcher, Croatia}
\newtheorem{introtheorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{introcorollary}[introtheorem]{Corollary}

\newtheorem{proposition}[lemma]{Proposition}
\numberwithin{equation}{section}

\allowdisplaybreaks[1]
\newcommand{\J}{\widetilde J}

\newcommand{\Qp}{\mathbb Q_p}
\newcommand{\ii}[1]{\mathbf 1_{\{#1\}}}
\title[Normalized Kimoto--Wakayama congruences]{Bernoulli values and normalized congruences for the Kimoto--Wakayama numbers}
\date{December 29, 2026}
\hypersetup{pdftitle={Bernoulli values and normalized congruences for the Kimoto--Wakayama numbers},pdfauthor={Santiago Pineda Montoya and Vedran Men{\dj}u\v{s}i\'c}}
\begin{document}
\begin{abstract}
We study the ratios in Conjecture 3.6 of Kimoto and Wakayama. For every
prime $p\ge5$, multiplier $m\ge1$ and offset $0\le d\le(p-1)/2$, we
obtain both normalized congruences at $s=mp-d$ and all admissible heights
provided that $p$ does not divide the numerator of $B_{2d}(1/2)$.
The endpoint $2d=p-1$ is included. A criterion in terms of one factorial-scaled
value applies to all weights in the original range at heights at least
two. Its proof uses a common binomial factor in consecutive truncations
and cancellation over half a block in the odd family.
For every odd prime we establish periodicity in the multiplier at each fixed precision along lines of slope one in the weight parameter. At three this gives two exact classifications of simultaneous failure, with densities $10/729$ and $28/243$.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}
Kimoto and Wakayama introduced normalized Ap\'ery-like numbers in their
study of the spectral zeta function of the non-commutative harmonic
oscillator \cite[Sections 3.4--3.5]{KW}. Their Conjecture 3.6 compares
two rational numbers with the same denominator. That division can
remove powers of the prime. We determine a range in which one can
divide and still retain the entire predicted modulus.

Fix an odd prime $p$. Write $v=v_p$, with $v(p)=1$ and $v(0)=+\infty$.
Congruence modulo $p^r$ in $\Qp$ means that the difference has
valuation at least $r$. For a positive integer $s$ and
$\delta\in\{0,1\}$ put
\[
 k=2s+2-\delta,\qquad w=2s+\delta.
\]
The choices $0,1$ correspond to the even and odd families, respectively.
The definitions by finite sums come from
\cite[Theorem 3.5, p.~235]{KW}. Write
\[
 b_j=4^{-j}\binom{2j}{j},\quad x_j=j+\tfrac12,\quad
 z_j=x_j^2\quad(j\ge0).
\]
For each integer $N\ge0$ use the convention that an empty sum is zero
and an empty product is one. Then
\begin{equation}\label{KWsum}
 \J_k(N)=\sum_{u=0}^{N}(-1)^{u+s}\binom Nu b_u^2
 \sum_{0\le j_1<\cdots<j_s<u}
 \frac{1}{z_{j_1}\cdots z_{j_s}}
 \left(\frac{1}{2x_{j_1} b_{j_1}^2}\right)^\delta .
\end{equation}
The factor at the smallest index in the odd family will require
particular care.

For a positive integer $m$ define
\[
 X_n(m)=p^{wn}\J_k(mp^n)\quad(n\ge0),\qquad D(m)=X_1(m).
\]
For positive $n$ with $s\le mp$ and $s\le mp^{n-1}$, the prediction
of \cite[Conjecture 3.6, p.~238]{KW}, when $D(m)\ne0$, reads
\begin{equation}\label{target}
 \frac{X_n(m)}{D(m)}
 \equiv\frac{X_{n-1}(m)}{D(m)}
 \not\equiv0\pmod{p^n}.
\end{equation}
We call these heights admissible. A unit on either side gives the
required nonvanishing if the congruence holds. Theorem 3.10 of
\cite{KW} proves the comparison before division in the even family
for $1\le m<p/2$. Liu \cite{Liu} treats the corresponding odd
supercongruence proposed in \cite[Remark 3.5]{KW}. Our proofs below
use \eqref{KWsum} and supply the needed estimates directly.

The unrestricted prediction fails. The trureturing dossier \cite{TT}
gives an even counterexample. Our earlier work \cite[Theorem 23.1]{PM}
gives failures in both families for $p=7$ and $s=7m-2$ at heights
three through seven. We distinguish the obstruction on this particular
boundary from the positive result below. Section~\ref{examples} gives
short checks using other parameters, including an odd failure at $p=5$.

\subsection{Main results}
Define the Bernoulli polynomials by
\[
 \frac{t e^{xt}}{e^t-1}=\sum_{r\ge0} B_r(x)\frac{t^r}{r!},
 \qquad h_d=B_{2d}(1/2).
\]
A denominator at $p$ is allowed in the numerator condition that follows.
Put $M=mp$ and $a=v(M)\ge1$. For fixed $s,\delta$ set
\[
 Y_i=(M!)^2p^{wi}\J_k(Mp^i)\qquad(i\ge0).
\]
Then $Y_i=(M!)^2p^{-w}X_{i+1}(m)$.

\begin{introtheorem}[Regular offsets]\label{thA}
Let $p\ge5$ be prime, $m\ge1$, $0\le d\le(p-1)/2$, and $s=mp-d$.
Suppose $p$ does not divide the numerator of $h_d$ in lowest terms.
For each $\delta\in\{0,1\}$ and every admissible $n$,
\[
 \frac{X_n(m)}{D(m)}
 \equiv\frac{X_{n-1}(m)}{D(m)}
 \equiv1\pmod{p^2},\qquad
 \frac{X_n(m)-X_{n-1}(m)}{D(m)}\in p^n\Zp.
\]
The sequence $(Y_i)_{i\ge0}$ converges to a nonzero limit $Y_\infty$.
For $i\in\mathbb Z_{\ge0}\cup\{\infty\}$,
\[
 v(Y_i)=
 \begin{cases}
 0,&d=0,\\
 (1-\delta)a-\ii{2d=p-1},&1\le d\le(p-1)/2 .
 \end{cases}
\]
\end{introtheorem}
For these offsets $s>m$, so the first admissible height is two.
See Section~\ref{finish} for the proof. For instance $h_1=-1/12$
gives both congruences for all $p\ge5$ at $s=mp-1$, whereas
$h_2=7/240$ explains the exclusion of seven at $s=mp-2$.
No exclusion of seven is needed at $s=7m-3$.

The next assertion uses a single value at the original denominator.
It is useful when the offset exceeds the range above.
\begin{introtheorem}[Comparison with a common factor]\label{thB}
For a prime $p\ge5$, $m\ge1$, $1\le s\le M=mp$, and
$\delta\in\{0,1\}$, put
\[
 \lambda_i=\left(\frac{b_{Mp^i}}{b_{Mp^{i-1}}}\right)^2,\qquad
 c=(1-\delta)a .
\]
Then for all $i\ge1$,
\[
 v(\lambda_i-1)\ge i+a,\qquad
 v(Y_i-\lambda_iY_{i-1})\ge i+1+c.
\]
In particular $Y_i$ converges in $\Qp$. If $v(Y_0)\le c$, then
\[
 v(Y_i)=v(Y_\infty)=v(Y_0),\qquad
 \frac{Y_i-Y_{i-1}}{Y_0}\in p^{i+1}\Zp .
\]
Thus \eqref{target} holds with units for every $n\ge2$ under
this valuation condition.
\end{introtheorem}
The proof occupies Sections~\ref{bounds}--\ref{step}. The statement
at $n=1$ when $s\le m$ would involve $X_0(m)$, which is outside the
sequence of $Y_i$.

\begin{introcorollary}[Change of multiplier]\label{thC}
Under the valuation condition in Theorem~\ref{thB}, fix $s,\delta$
and write $m'=mp^b$ for an integer $b\ge1$. At every $n\ge1$,
\[
 \frac{X_n(m')-X_{n-1}(m')}{D(m')}\in p^{n+b}\Zp,\qquad
 \frac{X_n(m')}{D(m')},\ \frac{X_{n-1}(m')}{D(m')}\in\Zp^\times .
\]
\end{introcorollary}
The proof is given in Section~\ref{finish}.

\begin{introtheorem}[Simultaneous failures at three]\label{thD}
Put $p=3$. In the following two rows \eqref{target} fails for both values of $\delta$ simultaneously if and only if $m$ belongs to one of the indicated residue classes.
\[
\begin{array}{ccclc}
\toprule
n&s&\text{range}&\text{classes of }m&\text{natural density}\\\midrule
1&m-3&m\ge4&4\bmod81,\quad691\bmod729&10/729\\
2&m+5&m\ge3&2\bmod9,\quad123\bmod243&28/243\\\bottomrule
\end{array}
\]
\end{introtheorem}
The proof in Sections~\ref{trans}--\ref{census} uses a congruence in the multiplier, uniform in the height, followed by an exact finite computation. In each row the range is the full admissible one. In the complement at least one parity satisfies \eqref{target}. This does not imply that both succeed.

\section{Proof strategy and dependencies}
The first step is to retain the outer factor $b_u^2$ while estimating
the inner sum in \eqref{KWsum}. The denominator at the smallest odd
index can then cost at most one digit. For the even family we sum
over units in a complete interval. For the odd family we group one
aligned index with the following half-block before comparing heights.
The two arguments allow the same outer factor $\lambda_i$.
An independent polynomial calculation then evaluates $Y_0$.

\begin{center}
\begin{tikzpicture}[font=\small,>=Stealth,
 n/.style={draw,rounded corners=2pt,align=center,inner sep=4pt,text width=36mm},
 m/.style={n,thick,fill=black!6},
 e/.style={n,dashed,draw=citeblue},
 every path/.style={line width=.45pt}]
\node[e,text width=43mm] (kw) at (0,0) {Kimoto--Wakayama\\\cite[Thm.~3.5]{KW}, \eqref{KWsum}};
\node[n] (b) at (-4.6,-1.7) {Chain bounds\\Lemma~\ref{reserve}};
\node[n] (o) at (0,-1.7) {Outer factors\\Lemma~\ref{outer}};
\node[n] (a) at (4.6,-1.7) {Boundary polynomial\\Lemma~\ref{poly}};
\node[n] (e) at (-4.6,-3.3) {Unit intervals\\Lemma~\ref{units}};
\node[n] (h) at (0,-3.3) {Half-block identity\\Lemma~\ref{half}};
\node[n] (d) at (4.6,-3.3) {Bernoulli values\\Lemma~\ref{bern}};
\node[m] (B) at (-2.3,-5.1) {Theorem~\ref{thB}\\Section~\ref{step}};
\node[m] (A) at (4.6,-5.1) {Theorem~\ref{thA}\\Section~\ref{finish}};
\node[m] (C) at (-2.3,-6.7) {Corollary~\ref{thC}\\Section~\ref{finish}};
\draw[->] (kw) -- (b);
\draw[->] (kw) -- (a);
\draw[->] (b.south east) -- ++(.14,-.25) -| ([xshift=-1.4mm]B.north);
\draw[->] (o.south west) -- ++(-.14,-.25) -| ([xshift=1.4mm]B.north);
\draw[->] (e.south) -- (B.west);
\draw[->] (h.south) -- (B.east);
\draw[->] (a) -- (d);
\draw[->] (d) -- (A);
\draw[->] (B) -- (A);
\draw[->] (B) -- (C);
\node[n] (pr) at (-4.6,-8.35) {Periodicity\\Proposition~\ref{period}};
\node[n] (cc) at (0,-8.35) {Exact enumeration\\Section~\ref{census}};
\node[m] (dd) at (4.6,-8.35) {Theorem~\ref{thD}\\Section~\ref{census}};
\draw[->] (b.west) -- ++(-.25,0) |- (pr.west);
\draw[->] (pr) -- (cc);
\draw[->] (cc) -- (dd);
\end{tikzpicture}
\end{center}
The dashed box denotes the external identity. Thin boxes denote
auxiliary statements and shaded boxes the main conclusions. The
recurrence used in the examples is an independent check.

\section{Valuations of individual chains}\label{bounds}
The carry count and the possible loss at an odd terminal adapt
the calculation for $p=7$, $d=2$ in \cite[Section 23.1]{PM}. We
retain the factorial quotient at each cutoff for general weights.
At level $i\ge0$ put $P=p^i$ and $N=MP$. Call an index $j$ principal
if $P\mid 2j+1$. Such indices are
\[
 L_A=P A+(P-1)/2\qquad(0\le A<M).
\]
At any positive level call an index aligned if $p\mid 2j+1$.
Write
\[
 A_i(j)=\frac{P^2}{x_j^2},\qquad
 K_i(j)=\frac{P^3}{2x_j^3 b_j^2}.
\]
At a cutoff $u$ a chain is a choice of the $s$ increasing indices
in \eqref{KWsum}. In the even family all factors are $A_i$. In the odd
family use $K_i$ at the smallest index, called the terminal, followed
by $s-1$ square factors $A_i$. Write $G_i$ for the product of these
factors multiplied by $(M!)^2 b_u^2$, before applying the sign and
$\binom Nu$. The sum of all $G_i$ at $u$ is denoted by $F_i(u)$, so
\begin{equation}\label{summation}
 Y_i=\sum_{u=0}^{N}(-1)^{u+s}\binom Nu F_i(u).
\end{equation}

\begin{lemma}[Factorial compensation]\label{reserve}
Write $\ell=\lfloor u/P\rfloor$ and
$R=2v(M!/\ell!)$. Every square at a nonprincipal index $j$ contributes
a gain of $2(i-v(2j+1))$ in the following lower bound:
\[
 v(G_i)\ \ge\ R+
 \sum_{\substack{j\ {\rm square}\\ P\nmid 2j+1}}2(i-v(2j+1))+T.
\]
For the even family $T=0$. For the odd family with terminal $j$ one
may take
\[
 T=
 \begin{cases}
 i-r,&r=v(2j+1)<i,\\
 2v(A!)-v(2A+1),&j=L_A .
 \end{cases}
\]
In the first case $T$ increases by two if $j\bmod p<(p-1)/2$.
Always $T\ge-1$ and in the odd family $T\ge i-r$. The only possible
negative contribution occurs at $A=(p-1)/2$.
\end{lemma}
\begin{proof}
For $h\ge0$ put $V_h=v(\prod_{a=0}^{h-1}(2a+1))$. The number $t$ of
principal positions strictly below $u=P\ell+v_0$ is
$\ell+\ii{2v_0\ge P}$. Write
\[
 C_i(u)=\sum_{\nu=1}^i
 \left(\left\lfloor\frac{2u}{p^\nu}\right\rfloor
 -2\left\lfloor\frac{u}{p^\nu}\right\rfloor\right).
\]
Each summand is zero or one. Counting the multiples of powers of $p$
in the factorials of $b_u$ gives
\begin{equation}\label{carry}
 v(b_u)=C_i(u)+V_t-v(\ell!).
\end{equation}
Indeed, the higher terms of the factorial count give
$v((2\ell+\ii{2v_0\ge P})!)-2v(\ell!)$.
The product of the even factors in this factorial is $2^\ell\ell!$.
This proves \eqref{carry}, including $i=0$.

Selecting all $t$ principal squares costs $-2V_t$.
Omitting any such square indexed by $A$ returns $2v(2A+1)$.
Combined with \eqref{carry}, this already proves the even bound,
after dropping $2C_i(u)\ge0$. For the odd bound let $D$ count
the principal positions at or below the terminal $j$. Their omission
from the squares is compulsory, so their gain and the terminal yield
\[
 2V_D+3(i-r)-2v(b_j).
\]
If $j$ is nonprincipal, put $A=\lfloor j/P\rfloor$. Now $D$ counts
the principal positions strictly below $j$ as well. By \eqref{carry}
the last expression equals $2v(A!)+3(i-r)-2C_i(j)$.
For $1\le\nu\le r$, the residue of $j$ modulo $p^\nu$ is
$(p^\nu-1)/2$, so $C_i(j)\le i-r$. If $j\bmod p<(p-1)/2$ then
$r=0$ and the first summand vanishes too, giving the extra two.

At $j=L_A$ we have $D=A+1$, $r=i+v(2A+1)$,
$C_i(j)=0$ and $v(b_j)=V_A-v(A!)$. Substitution gives the stated
principal expression. If $v(2A+1)=b\ge2$, then
\[
 2v(A!)\ge2\lfloor A/p\rfloor\ge p^{b-1}-1\ge b.
\]
If $b=1$ and $A\ge p$, the same conclusion holds. The only
$0\le A<p$ with $b=1$ is $(p-1)/2$. This proves all claims.
\end{proof}

For $u<N$ the bound includes $R\ge2a$, since $\ell<M$. We will need
that extra power when an outer binomial coefficient changes. At the
endpoint $u=N$ we keep its relative change exactly.

\begin{lemma}[Outer comparison]\label{outer}
Let $i\ge1$, $N=Mp^i$ and $1\le u\le N/p$. Then
\[
 v\left(\binom N{pu}\left(\frac{b_{pu}}{b_u}\right)^2
             -\lambda_i\binom{N/p}u\right)\ge i+a,\qquad
 v(\lambda_i-1)\ge i+a.
\]
The expression inside the first valuation is zero at $u=N/p$.
For $0<u<N$ with $p\nmid u$, $v(\binom Nu)\ge i+a$.
\end{lemma}
\begin{proof}
For integers $H\ge t\ge1$ use the product for
$\binom{pH}{pt}=(H/t)\binom{pH-1}{pt-1}$. Removing the factors
at multiples of $p$ gives
\[
 \frac{\binom{pH}{pt}}{\binom Ht}
 =\prod_{\substack{1\le j<pt\\p\nmid j}}(1-pH/j)
 \equiv1\pmod{p^{1+v(H)}} ,
\]
since the number of remaining factors is $(p-1)t$, an even number.
Apply this first with $H=N/p$, then with $H=2u$, $t=u$.
The factor $4^{(p-1)u}$ is one modulo $p^{1+v(u)}$ by Fermat's
theorem and successive binomial expansion. It follows that
$b_{pu}/b_u\equiv1\bmod p^{1+v(u)}$, in particular giving the
estimate for $\lambda_i$. Finally
\[
 v\left(\binom{N/p}u\right)\ge v(N/p)-v(u)
\]
by extracting $(N/p)/u$. This offsets any loss from $v(u)$.
The same extraction with $N$ proves the last assertion.
\end{proof}

\section{Two cancellations in complete intervals}\label{intervals}
From here through Section~\ref{finish} assume $p\ge5$ and $q=(p-1)/2$.
At a cutoff divisible by $p$, the aligned indices have the form
$pj+q$. For each such index,
\[
 A_i(pj+q)=A_{i-1}(j),\qquad
 K_i(pj+q)=K_{i-1}(j)(b_j/b_{pj+q})^2 .
\]
We first control the cost of new squares at the endpoint. Then
we compute the change in a terminal together with the indices
immediately following it.

\begin{lemma}[Unit intervals]\label{units}
Let $N=Mp^i$, $i\ge1$. For any $t\ge1$,
\[
 [T^t]\prod_{\substack{0\le j<N\\p\nmid 2j+1}}
 (1+T A_i(j))\ \in\ p^{i+a+1}\Zp .
\]
Also, if $u$ is divisible by $p$ and $J=pA+q<u$, then
\[
 \sum_{\substack{J<j<u\\p\nmid 2j+1}} x_j^{-2}\equiv0\pmod p.
\]
\end{lemma}
\begin{proof}
Put $L=i+a$. Modulo $p^L$, the half-integers $x_j$ run through
complete residue systems. For every $h\ge1$ the sum of $x_j^{-2h}$
over the indicated units is divisible by $p^{L-1}$. Indeed at level
$L=1$ the assertion is integrality. For $L\ge2$, adding the $p$
lifts $x+rp^{L-1}$ of a unit modulo $p^{L-1}$ gives
\[
 \sum_{r=0}^{p-1}(x+rp^{L-1})^{-2h}
 \equiv p x^{-2h}\pmod{p^L}.
\]
The linear correction vanishes since $\sum r$ is divisible by $p$,
and higher terms contain $p^{2(L-1)}$. Induction proves the claim.
If $e_t$ is the elementary symmetric sum of the unit inverse squares,
logarithmic differentiation of their product gives
\[
 t e_t=\sum_{h=1}^t(-1)^{h-1}e_{t-h}\sum_{j}x_j^{-2h}.
\]
Thus $p^{2it}e_t$ has valuation at least
$2it+L-1-v(t)\ge L+1$, as $v(t)\le t-1$.
For the other sum, the initial partial block has residues $1,\ldots,q$
and each full block runs through all nonzero residues.
The complete sum of inverse squares vanishes modulo $p$, since
multiplication by $2$ preserves the set and $4\not\equiv1\bmod p$.
The partial sum is half the complete one by pairing opposite residues.
\end{proof}

\begin{lemma}[Half-block cancellation]\label{half}
Let $i\ge1$, $j\ge0$, $L=2j+1$, $r=v(L)$ and $J=pj+q$.
Then
\[
 \frac{\sum_{t=0}^q K_i(J+t)}{K_{i-1}(j)}
 \equiv1\pmod{p^{r+2}}.
\]
\end{lemma}
\begin{proof}
Put $H_q=\sum_{t=1}^q1/t$. We shall use
\begin{equation}\label{halfaux}
 \frac{4^{p-1}-1}{p}\equiv-H_q,\qquad
 \sum_{t=1}^q\frac{b_t^2}{2t}\equiv-H_q\pmod p .
\end{equation}
For the first congruence, expand $(1+1)^p-2$ and use
$\binom pt\equiv p(-1)^{t-1}/t\bmod p^2$ for $0<t<p$.
The resulting alternating sum is $H_{p-1}-H_q\equiv-H_q\bmod p$
by pairing $t,p-t$. Squaring $2^{p-1}$ gives the assertion.

For the second congruence, use the rational identity
\[
 \prod_{h=1}^q\frac{h-X}{h+X}
 =1+\sum_{t=1}^q(-1)^t\binom qt\binom{q+t}t\,\frac{X}{X+t}.
\]
At $X=-t$ the residue on the left is
$(-1)^{t-1}(q+t)!/(t!(t-1)!(q-t)!)$, the same as on the
right. The difference is constant since both functions are bounded
at infinity, and it vanishes at zero. Differentiation at zero yields
$-2H_q$ on the left. On the right,
$(-1)^t\binom qt\binom{q+t}t\equiv b_t^2\bmod p$ follows by
replacing $q$ by $-1/2$ in the two products. This gives \eqref{halfaux}.

Removing the multiples of $p$ from
$(-1)^J\binom{2J}J=\prod_{u=1}^J(1-pL/u)$ leaves
$(-1)^j\binom{2j}j$ as the removed product. Therefore
\begin{align*}
 \frac{K_i(J)}{K_{i-1}(j)}
 &=4^{(p-1)L}\prod_{\substack{1\le u\le J\\p\nmid u}}
                 (1-pL/u)^{-2}\\
 &\equiv1+pL\left(\frac{4^{p-1}-1}{p}+2H_q\right)
 \equiv1+pL H_q\pmod{p^{r+2}}.
\end{align*}
Indeed full blocks of unit reciprocals vanish modulo $p$.
The terms of order $h\ge2$ in $(1+(4^{p-1}-1))^L$
have valuation at least $h+r-v(h)\ge r+2$, by extracting $L/h$
from $\binom Lh$.

For $1\le t\le q$ we have
\[
 \frac{b_{J+t}}{b_J}
 =\prod_{u=1}^t\frac{pL/2+u-1}{pL/2+u-1/2}
 \ \in\ \frac{pL}{2t b_t}(1+p\Zp).
\]
Here the first numerator is $pL/2$, the remaining numerators have
product congruent to $(t-1)!$, and the denominator reduces to
$t! b_t$. It follows that
\[
 \frac{K_i(J+t)}{K_i(J)}
 =\left(\frac{pL}{pL+2t}\right)^3
       \left(\frac{b_J}{b_{J+t}}\right)^2
 \equiv pL\frac{b_t^2}{2t}\pmod{p^{r+2}} .
\]
Summing these ratios and including $t=0$ gives $1-pL H_q$
at this precision. Multiplication by the aligned ratio proves the lemma.
\end{proof}

\section{Comparison of consecutive heights}\label{step}
We prove Theorem~\ref{thB}. Let $i\ge1$, $N=Mp^i$ and
$c=(1-\delta)a$. The required absolute precision is $i+1+c$.
At $p\nmid u$ the cutoffs satisfy $u<N$. Lemmas~\ref{reserve}
and~\ref{outer} give valuation at least $i+a+2a-\delta\ge i+1+c$
for every contribution. The cutoff zero has no chains. We treat
the remaining cutoffs in the form $pu$.

\subsection{Removing unaligned squares}
In the even family a chain with an unaligned square at $pu<N$
has valuation at least $2a+2i\ge i+a+1$. At $pu=N$ fix the
aligned squares and sum over all sets of $t\ge1$ unaligned ones.
Their sum belongs to $p^{i+a+1}\Zp$ by Lemma~\ref{units}.
The product of the aligned factors with $(M!)^2b_N^2$ is integral
by the proof of Lemma~\ref{reserve}, which applies to any number of
squares, including zero. This deals with the entire even family.

For the odd family the elementary bound is $2i-1$, sufficient for
$i\ge2$. At $i=1$ it suffices to reach two. A terminal of nonnegative
cost or at least two unaligned squares already gives that precision.
In the exceptional case the terminal is principal, so it has the
form $J=pA+q$. Fix this terminal and all aligned squares. The unique
unaligned square may occupy any nonaligned position strictly
between $J$ and $pu$. Its sum has valuation at least three by the
second part of Lemma~\ref{units} and the factor $p^2$ in $A_1$.
The other factors have valuation at least $-1$ by
Lemma~\ref{reserve}. This supplies the desired two digits.

\subsection{Grouping the odd terminal}
The retained square indices have the form $ph+q$, $0\le h<u$.
An odd terminal whose residue modulo $p$ is less than $q$ has
valuation contribution at least $i+2$ by Lemma~\ref{reserve}. Every
other terminal is uniquely $pj+q+t$, $0\le t\le q$. For fixed $j$
these positions all lie in $[pj,p(j+1))$. They precede precisely
the aligned squares with $h>j$. Consequently they form complete
half-blocks, even at the last allowed index. The retained chains
are grouped over the chains at cutoff $u$ one level lower.

For an old chain with terminal $j$ put $r=v(2j+1)$. The change in
its terminal factor after grouping has relative valuation at least
$r+2$ by Lemma~\ref{half}. Its old normalized weight has valuation
at least $i-1-r$ by Lemma~\ref{reserve}, and the outer ratio
$(b_{pu}/b_u)^2$ is a unit by Lemma~\ref{outer} and its proof.
Thus the error has valuation at least $i+1$ even when $r>i-1$.
In the even family all retained terms correspond exactly under
the change of indices. Together these arguments give
\begin{equation}\label{aligned}
 F_i(pu)\equiv (b_{pu}/b_u)^2F_{i-1}(u)
                  \pmod{p^{i+1+c}} .
\end{equation}

\subsection{Completing the comparison}
The signs in \eqref{summation} are unchanged because $p$ is odd.
For $u<N/p$, replacing the outer coefficient of $F_{i-1}(u)$ in
\eqref{aligned} after multiplication by $\binom N{pu}$ with
$\lambda_i\binom{N/p}u$ costs at least $i+a+2a-\delta$
digits by Lemmas~\ref{outer} and~\ref{reserve}. At $u=N/p$ the
two coefficients coincide exactly. Summing proves
\[
 Y_i-\lambda_iY_{i-1}\in p^{i+1+c}\Zp .
\]
The absolute bound $v(Y_i)\ge-\delta$ follows from
Lemma~\ref{reserve}, hence the ordinary differences have valuation
at least $\min(i+1+c,i+a-\delta)$, tending to infinity.
If $v(Y_0)=v_0\le c$, induction gives
\[
 v(Y_i-Y_{i-1})\ge\min(i+1+c,i+a+v_0)\ge i+1+v_0.
\]
Indeed, starting with $v(Y_{i-1})=v_0$, this strict gain preserves
the valuation at the next step. The limit therefore has the same
valuation and $Y_i/Y_0\equiv1\bmod p^2$ at every height.
As $X_n(m)/D(m)=Y_{n-1}/Y_0$ for $n\ge1$, this proves
Theorem~\ref{thB}.\hfill$\square$

\section{The initial polynomial and its first coefficients}\label{initial}
We determine the initial valuation without evaluating any higher
truncation. Let $d\ge0$. For an integer $N>d$ define
\[
 P_{d,\delta}(N)=(N!)^2\J_{2(N-d)+2-\delta}(N).
\]
Write $e_h([u,v))$ for the elementary symmetric polynomial of degree
$h$ in $z_u,\ldots,z_{v-1}$ for integers $0\le u\le v$, with
$e_0=1$. A binomial with indeterminate upper argument denotes the
falling factorial divided by the corresponding factorial.

\begin{lemma}[Complementary indices]\label{poly}
For $N>d$ put $W_\ell(N)=(-1)^{d+\ell}\binom N\ell
(N(N-1)\cdots(N-\ell+1))^2$. Then
\begin{align}
 P_{d,0}(N)&=\sum_{\ell=0}^d W_\ell(N)e_{d-\ell}([0,N-\ell)),\label{P0}\\
 P_{d,1}(N)&=\sum_{\ell=0}^d W_\ell(N)
 \sum_{j=0}^{d-\ell}\frac{(j!)^2}{2j+1}
 e_{d-\ell-j}([j+1,N-\ell)).\label{P1}
\end{align}
Both expressions extend to polynomials in $N$ over $\mathbb Q$ of
degree at most $3d$. If $2d\le p-1$ and
$\tau=\ii{2d=p-1}$, then
\[
 p^\tau P_{d,\delta}(N)\in\mathbb Z_{(p)}[N],
\]
where $\mathbb Z_{(p)}$ consists of rational numbers with denominator
prime to $p$.
\end{lemma}
\begin{proof}
In \eqref{KWsum} put $s=N-d$ and $u=N-\ell$. Since there are $s$
chosen indices, $0\le\ell\le d$. Completing to all $u$ positions gives
$b_u^2\prod_{j<u}z_j^{-1}=1/(u!)^2$ and leaves $d-\ell$ omitted
positions. Thus the even expression has outer factor $W_\ell(N)$
and each omission supplies $z_j$. For an odd terminal $j$, all
positions below it are omitted. Their product $(j!)^2b_j^2$ cancels
the $b_j^2$ in the extra terminal denominator. Choosing the other
omissions gives \eqref{P1}.

For a variable endpoint $H$ put
$S_r(H)=\sum_{j<H,\ j\ge0}(j+1/2)^{2r}$ initially on nonnegative
integers. Expansion of the summand in the basis $\binom jt$ for
$0\le t\le2r$ gives coefficients integral at odd primes, since
they are finite differences of the values at $0,\ldots,2r$.
Summing replaces $\binom jt$ by $\binom H{t+1}$. Thus
$S_r(H)$ is polynomial of degree at most $2r+1$ and has integral
coefficients at $p$ if $2r+1<p$. At $2r+1=p$ multiplication by
$p$ suffices. Newton's identities
\[
 h e_h([0,H))=\sum_{r=1}^h(-1)^{r-1}e_{h-r}([0,H))S_r(H)
\]
give degree at most $3h$ by induction. For $h\le d\le(p-1)/2$,
only $r=h=d=(p-1)/2$ can require the extra factor $p$.
Removing an initial interval amounts to division of the generating
series by $\prod_{u=0}^j(1+z_u T)$ whose constant coefficient is one.
This preserves the degree bound and integrality estimates.
The only possible additional denominator $2j+1=p$ in \eqref{P1}
requires $j=d=(p-1)/2$ and $\ell=0$, where the symmetric polynomial
has degree zero. Since $W_\ell$ has degree $3\ell$ and $\ell!$
is a unit in the range in question, the lemma follows.
\end{proof}

\begin{lemma}[Two Bernoulli evaluations]\label{bern}
For every $d\ge1$,
\[
 P_{d,0}(0)=0,\qquad P'_{d,0}(0)=-h_d/d,\qquad P_{d,1}(0)=h_d .
\]
At $2d=p-1$ one has $p h_d\equiv-1\bmod p$.
\end{lemma}
\begin{proof}
For $\ell\ge1$, $W_\ell$ has a triple zero at zero. In
\eqref{P0} and \eqref{P1} we can retain just $\ell=0$ to compute
the indicated values. For the even case consider
$E_N(T)=\sum_{h\ge0}e_h([0,N))T^h$ with polynomial coefficients
in $N$. Its formal logarithm satisfies
\[
 \log E_N(T)=\sum_{r\ge1}\frac{(-1)^{r-1}}r S_r(N)T^r,\qquad
 S_r(N)=\frac{B_{2r+1}(N+1/2)-B_{2r+1}(1/2)}{2r+1}.
\]
The second identity follows by summing the polynomial difference
$B_j(x+1)-B_j(x)=jx^{j-1}$ from the defining series. The same series
gives $B'_j(x)=jB_{j-1}(x)$. At $N=0$ we have $E_0=1$, so the
$N$-derivatives of $E_N$ and $\log E_N$ there coincide. Multiplying
the coefficient of $T^d$ by $(-1)^d$ gives the first two claims.

For the odd evaluation put
$H_{h,j}=[T^h]\prod_{i=0}^j(1-z_iT)^{-1}$. Removing the initial
positions from $E_0=1$ in \eqref{P1} yields
\[
 P_{d,1}(0)=\sum_{j=0}^d
       \frac{(-1)^j(j!)^2}{2j+1} H_{d-j,j}.
\]
Define a rational linear functional by $\mathcal L(x^r)=B_r(1/2)$.
The polynomial identity
\[
 x^{2d}=\sum_{j=0}^d H_{d-j,j}\prod_{i=0}^{j-1}(x^2-z_i)
\]
follows by induction from $d=0$. Multiplication by $x^2$ appends
$x^2-z_j$ or multiplies by $z_j$, giving the recursion
$H_{h,j}=H_{h,j-1}+z_jH_{h-1,j}$ with the empty product convention
and negative coefficients zero. The product in this formula is the
falling factorial of $x+j-1/2$ of order $2j$. With
$t=\log(1+T)$ in the Bernoulli series,
\[
 \mathcal L((1+T)^x)=(1+T)^{1/2}\frac{\log(1+T)}T .
\]
The functional applied to the falling factorial therefore gives
\[
 (2j)![T^{2j+1}](1+T)^j\log(1+T)
 =(2j)!\left.\frac{d}{dy}\binom y{2j+1}\right|_{y=j}
 =\frac{(-1)^j(j!)^2}{2j+1}.
\]
The last equality differentiates the sole vanishing factor $y-j$.
This proves the evaluation at zero. For $d=q=(p-1)/2$ multiplying
the displayed sum for $P_{d,1}(0)$ by $p$ leaves only
$(-1)^q(q!)^2$ modulo $p$. This is $(p-1)!\equiv-1\bmod p$ by
pairing opposite factors and then grouping inverse pairs in the
multiplicative group.
\end{proof}

\section{Normalization and shifts}\label{finish}
For $d=0$ the only chain gives $Y_0=1$ in either parity.
For $1\le d\le(p-1)/2$, take $\tau=\ii{2d=p-1}$.
Lemmas~\ref{poly} and~\ref{bern} give
\[
 \begin{array}{ll}
 p^\tau Y_0\equiv-p^\tau M h_d/d\pmod{p^{2a}},&\delta=0,\\
 p^\tau Y_0\equiv p^\tau h_d\pmod{p^{a}},&\delta=1 .
 \end{array}
\]
Indeed $Y_0=P_{d,\delta}(M)$ and $v(M)=a$. By the numerator
condition and the two lemmas, $p^\tau h_d$ is a unit, including
at the endpoint. Since $p\nmid d$, these congruences imply
$v(Y_0)=(1-\delta)a-\tau$. This is at most $c$, and
$mp-d>m$ since $m(p-1)>d$. Theorem~\ref{thB} now gives
all assertions of Theorem~\ref{thA}.

For the change of multiplier, the powers of $p$ from the shift
cancel exactly. At $b\ge1$ the ratios at heights $n,n-1$ are
$Y_{n+b-1}/Y_b$ and $Y_{n+b-2}/Y_b$. Both are units by
Theorem~\ref{thB} and the difference has valuation at least
$(n+b-1)+1=n+b$. This proves Corollary~\ref{thC}.\hfill$\square$

\section{Examples and limitations}\label{examples}
The following examples illustrate the cost of dividing by $D(m)$.
We give enough integer arithmetic to check them without any
$p$-adic approximation. In the table $h=v(D(m))$ and the three
entries in parentheses are
\[
 p^{-h}(D(m),X_{n-1}(m),X_n(m))\pmod{p^n}.
\]
The final column is the ordered pair of ratios at heights $n-1,n$.
\[
\begin{array}{cccccccr}
\toprule
 p&m&n&s&\delta& h &\text{scaled residues}&\text{ratios}\\ \midrule
3&4&1&1&1&-1&(1,2,1)&(2,1)\\
3&4&1&1&0&0 &(1,2,1)&(2,1)\\
5&3&2&6&1&9 &(17,17,7)&(1,21)\\
7&2&2&12&0&24&(39,39,18)&(1,8)\\
\bottomrule
\end{array}
\]
The row at five has $s=6\le15=mp=mp^{n-1}$, so it is inside the
printed domain even with $m<p$ and $n\ge2$. Its nonzero denominator
has valuation nine. The difference of the two scaled entries is
$-10$ modulo $25$, of valuation one, and $17^{-1}\equiv3\bmod25$.
The row at seven illustrates the exceptional numerator of $h_2$.
The failures at height one use $m=4$, which the statement of
Conjecture 3.6 permits.

Here is an exact recipe for the table. For a fixed parity set
$U_r(j)=4^j(j!)^2\J_{2r+2-\delta}(j)$ for $r\ge0$.
At $r=0$ the subscripts are two and one, respectively. By
\cite[(3.22) and the initial data on pp.~234--235]{KW}, for $j\ge1$
and $r\ge1$ one obtains
\[
 U_r(j)=(8j^2-8j+3)U_r(j-1)-16(j-1)^4U_r(j-2)+4U_{r-1}(j-1).
\]
The factor $16(j-1)^4$ comes from the two factorial steps and the
power of four. Start with $U_r(-1)=0$, $U_r(0)=\ii{r=0}$.
For the even base row use the first two terms of this recurrence,
or the binomial formula for $\J_2$ in \cite[p.~234]{KW}.
For the odd base use $U_0(j)=8j^3U_0(j-1)/(2j+1)$ from
$\J_1(j)=2^j j!/(2j+1)!!$.
For each row compute successively for $j=1,\ldots,mp^n$ and
$r=0,\ldots,s$. For $t=1,n-1,n$ substitute $j=mp^t$ in
\[
 X_t(m)=\frac{p^{wt}U_s(j)}{4^j(j!)^2}.
\]
Cancel the powers of $p$ before inverting the unit denominator.
An independent evaluation of \eqref{KWsum} is included in the code.

The condition on $Y_0$ is sufficient. We leave open an exact
description of normalized success when $v(Y_0)>c$, including
irregular Bernoulli numerators at a general offset. The estimates
for $Y_i$ alone do not classify the missing comparison with height
zero for $s\le m$. The positive results use $p\ge5$ in the sum
over a half interval of inverse squares.

\section{Periodicity as the multiplier varies}\label{trans}
Here $p$ is any odd prime. To work at height zero as well, use the original multiplier $m$ in place of $M=mp$ in the chain calculation of Section~\ref{bounds}. For a fixed integer $f$ let
\[
 s=m-f\ge1,\qquad V_i(m)=(m!)^2 X_i(m).
\]
The factorial is common to all heights. The formulas for individual chains, including Lemma~\ref{reserve}, used neither $p\mid M$ nor $s\le M$. They therefore apply at $M=m$ even if $s>m$. A sum with too few indices is zero.

\begin{proposition}\label{period}
Fix $K\ge1$. Put $B=\lfloor K/2\rfloor$, $D_*=\max(0,f+1+B)$, $W_*=\max(B,D_*)$ and let $E\ge1$ be least with $p^E>W_*$. Set $z=-2f$ if $f<0$ and $z=-1$ otherwise. Every $V_i(m)$ has valuation at least $z$. If $K>z$, put $L=K-z$. Whenever $m,m'\ge2D_*+3$, both weights are positive and $m'\equiv m\bmod p^{L+E}$, one has
\[
 V_i(m')\equiv V_i(m)\pmod{p^K}\qquad(i\ge0)
\]
in either parity.
\end{proposition}

\begin{proof}
\emph{Step 1. Bounds on the indices.}
Write $P=p^i$, $u=P\ell+v_0$, $0\le v_0<P$, $t=\ell+\ii{2v_0\ge P}$. These are the cutoff and the number of principal slots below it. Use $L_a=Pa+(P-1)/2$ also for $a\ge m$ to denote the continuation of the progression. Let $b$ count the nonprincipal squares. Of the $s-\delta$ squares, $s-\delta-b$ are principal. Thus the number $A$ of omitted principal squares is
\[
 A=t-(s-\delta-b)=f+\delta+b-(m-t).
\]
In an odd chain let $j$ be the terminal and let $d$ count the principal slots at or below $j$. All of them are omitted, so $d\le A$ and $j<L_A$. Write
\[
 T_j=\frac{P^3}{2x_j^3 b_j^2}\prod_{a=0}^{d-1} z_a .
\]
For even chains use the single convention $j=-1,d=0,T_j=1$. By Lemma~\ref{reserve}, $v(T_j)\ge-1$ and a negative valuation requires $j=L_{(p-1)/2}$. If $0\le j<L_0$, write $r=v(2j+1)<i$. The first $r$ summands of $C_i(j)$ in \eqref{carry} vanish. Its last also vanishes because $2j<P$. Consequently $C_i(j)\le i-r-1$ and
\[
 v(T_j)=3(i-r)-2C_i(j)\ge i-r+2\ge3.
\]
A chain costs at least $2b+v(T_j)$ in valuation. For $f<0$ write $a=-f$. Even chains require $b\ge a$. Odd chains require $b\ge a-1$. If $b=a-1$ then $A=0$ and the preceding bound gives $2b+3\ge2a$. If $b=a$ then $A\le1$, excluding the exceptional terminal since it requires $d=(p+1)/2$. Larger $b$ give at least $2a+1$. This proves $v(p^{2b}T_j)\ge z$ in all cases.

We may discard $b>B$, since $2(B+1)-1\ge K$. The remaining indices satisfy
\[
 0\le A\le D_*,\qquad m-t\le D_*,\qquad
 0\le r_0=Pm-u\le P(D_*+1).
\]
Hence for $m\ge2D_*+3$ all candidate cutoffs exceed every candidate terminal. For fixed $r_0$, $m-\ell$, $m-t$ and $v_0$ are fixed. In particular $t\ge D_*$, so the restrictions $0\le A\le t$ and $d\le A$ are unchanged on increasing $m$.

\smallskip\noindent\emph{Step 2. A coefficient formula.}
For nonzero rational $y$ put $\omega(y)=p^{-v(y)}y$. Set
\[
 U_i^*(u)=
 \frac{\prod_{0\le w<u,\ P\nmid2w+1}\omega(x_w)}
 {\prod_{1\le w\le u,\ P\nmid w}\omega(w)}.
\]
Since $b_u=\prod_{w=0}^{u-1}x_w/u!$, removing the principal factors and the denominator multiples of $P$ leaves this unit times a power of $p$. The removed factors give $P^{t-\ell}\prod_{a<t}x_a/\ell!$. Comparing valuations by \eqref{carry} therefore gives the exact identity
\[
 (m!)^2 b_u^2\prod_{a<t}z_a^{-1}
  =(m!/\ell!)^2p^{2C_i(u)}U_i^*(u)^2.
\]
Use the variable $Z$ and the polynomials
\[
 B_t^+(Z)=\prod_{a=0}^{t-1}(1+Zz_a),\qquad
 B_u^-(Z)=\prod_{\substack{0\le w<u\\P\nmid2w+1}}
          \big(1+Zp^{2(i-1-v(2w+1))}\omega(x_w)^{-2}\big).
\]
At $i=0$ the second product is empty. Each nonprincipal square contributes $p^2$ times its displayed linear coefficient. The compulsory omissions are already in $T_j$. The remaining $A-d$ omitted principal positions and $b$ selected nonprincipal ones are independent choices above $j$. Consequently for each triple $(r_0,b,j)$ the contribution to $V_i$ is
\begin{equation}\label{coef}
\begin{aligned}
 &(-1)^{f+r_0}\binom{Pm}{r_0}(m!/\ell!)^2p^{2C_i(u)} U_i^*(u)^2\,p^{2b}T_j\\
 &\hspace{9mm}\cdot\left([Z^{A-d}]\frac{B_t^+}{B_d^+}\right)
    \left([Z^b]\frac{B_u^-}{B_{j+1}^-}\right).
\end{aligned}
\end{equation}
Indeed $u+s=(P+1)m-r_0-f$ and $P$ is odd. The quotients have constant term one. The convention for even chains starts both products at the first index.

\smallskip\noindent\emph{Step 3. Periods of the products.}
Since $v(p^{2b}T_j)\ge z$, the remaining factors need only be preserved modulo $p^L$. Work in
$(\mathbb Z/p^L\mathbb Z)[Z]/(Z^{W_*+1})$. Use $H=1$ for $B^+$ and $H=P$ for $B^-$. Translating an index by $Hp^j$ preserves its factor modulo $p^j$ for $j\ge1$. For the second product, insert the factor one at ineligible indices. The valuation $r<i$ of an eligible $x_w$ is unchanged, and its unit changes by a multiple of $p^{i+j-r}$. In particular those factors already repeat modulo $p$ with period $P$. The first product repeats modulo $p$ with period $p$.

An interval of length $Hp^{E+1}$ has product one modulo $p$. Indeed the repeated blocks give a $p^E$th power, and Frobenius removes all nonconstant terms since $p^E>W_*$. Suppose every interval of length $Hp^j$ gives one modulo $p^q$ with $j\ge q+1$. The next $p$ such intervals agree modulo $p^j$ term by term. Their combined product therefore equals the $p$th power of the first modulo $p^j$, which is one modulo $p^{q+1}$. Starting with $j=E+1,q=1$ gives the claim at length $Hp^{L+E}$. These are exactly the increments in the upper bounds for a shift by $p^{L+E}$ in $m$.

\smallskip\noindent\emph{Step 4. Scalar factors.}
The number $C_i(u)$ depends only on $u\bmod P$. For $i\ge1$ a run of $p^{i+L-1}$ indices contributes ratio one modulo $p^L$ in $U_i^*$. Indeed both lists $x_w,w+1$ visit every residue once modulo $p^{i+L-1}$, and after exclusion of multiples of $P$ the corresponding unit parts still agree modulo $p^L$. At $i=0$ the ratio is one. The quotient $m!/\ell!$ is a falling factorial of fixed length.

Finally a positive increment $q$ in $Pm$ changes $\binom{Pm}{r_0}$ by
$\sum_{j=1}^{r_0}\binom qj\binom{Pm}{r_0-j}$, by multiplying the two binomial expansions. The identity $j\binom qj=q\binom{q-1}{j-1}$ gives a valuation at least $v(q)-\lfloor\log_p r_0\rfloor$ if $r_0>0$. Here $v(q)\ge i+L+E$ and $r_0\le P(D_*+1)\le p^{i+E}$. The case $r_0=0$ is constant. Thus \eqref{coef} is unchanged modulo $p^K$ for each retained triple. This proves the proposition.
\end{proof}

\section{Two complete classifications at three}\label{census}
We prove Theorem~\ref{thD}. The condition $s\ge1$ with $s=m-3$ requires $m\ge4$, and $3m\ge m+5$ requires $m\ge3$. These are also sufficient for the respective admissibility conditions.

\subsection{Nonzero denominators}
The recurrence in Section~\ref{examples} proves $\J_{2s+2-\delta}(j)>0$ for $j\ge s$. Here are the details. The even base $a_j=\J_2(j)$ equals the average of $(1-uv)^j$ for independent variables $u,v$ with density $1/(\pi\sqrt{t(1-t)})$ on $0<t<1$. Indeed the moment of order $l$ is $b_l$ by the substitution $t=\sin^2\theta$ and integration by parts, giving successive ratio $(2l-1)/(2l)$. Expand the binomial to recover the base sum. This proves $a_j>0$. The odd base $\J_1(j)$ is positive by its factorial expression.

Put $\J_{2s+2-\delta}(j)=a_j y_j$ with $s\ge1$. Divide the recurrence for $U_s(j)$ by $4^{j-1}((j-1)!)^2$ and subtract $y_{j-1}$ times the homogeneous one. For $j\ge2$ the result is
\[
 4j^2a_j(y_j-y_{j-1})=
 4(j-1)^2a_{j-2}(y_{j-1}-y_{j-2})+
 4\J_{2s-\delta}(j-1).
\]
The sum \eqref{KWsum} vanishes below $s$ and gives $\J_{2s+2-\delta}(s)=1/(s!)^2$ at $s$ by selecting all slots. The smallest index in the odd family is $j_1=0$ and its additional factor is one. Starting with $y_s>y_{s-1}=0$, induction first on $s$ and then on $j>s$ proves the assertion. Thus $V_1\ne0$.

\subsection{The finite decision procedure}
At both heights one side of \eqref{target} is one. For each parity let $a=3V_1$ and let $b'$ be $3V_0$ at height one and $3V_2$ at height two. They are integral at three by Proposition~\ref{period}. We test exactly
\[
 v(b'-a)\ge v(a)+n.
\]
Let $Q=3^{K+1}$ and take the residues of $a,b'$ modulo $Q$. Use $v(0)=+\infty$ on these representatives. Write $h=v(a\bmod Q)$, $w_0=v((b'-a)\bmod Q)$. If $w_0<\min(h+n,K+1)$ there is failure. If $h+n\le K+1$ and $w_0\ge h+n$ there is success. Otherwise refine. This is valid even at a zero residue because it only conceals a valuation at least $K+1$. For the joint question one success suffices to exclude a double failure.

Here are explicit instructions for the enumeration, using only finite integer operations.
\begin{enumerate}
\item Start with the single residue modulo one. Use the indicated successive values of $K$. Lift each undecided residue to every class modulo the new period $3^{L+E}$. Represent a class by its least member at least $15$ for $n=1$ and at least $11$ for $n=2$. These thresholds follow from the largest $D_*$, respectively six and four.
\item For both required indices $i$ sum three times \eqref{coef} modulo $Q$. Use $0\le r_0\le P(D_*+1)$, $0\le b\le B$, and discard $A\notin[0,t]$. In the odd case take $0\le j<\min(u,L_A)$, with $d=\lfloor(2j+1+P)/(2P)\rfloor$. In the even case use the convention in Step 1. Cancel common powers of three in $3T_j$ before modular inversion.
\item To multiply by $1+\alpha Z$ replace each coefficient $c_l$ by $c_l+\alpha c_{l-1}$ in descending order from $W_*$ to one. For division by a polynomial $\sum q_l Z^l$ with $q_0=1$, obtain successive quotient coefficients $r_l=c_l-\sum_{j=1}^l q_j r_{l-j}$. This computes both extractions in \eqref{coef} without division by nonunits. Apply the preceding valuation test.
\end{enumerate}
The counts are as follows. The last three columns are double failure, at least one success and undecided.
\[
\begin{array}{ccrrrrr}
\toprule n&K&3^{L+E}&\text{tested}&\text{both fail}&\text{some pass}&\text{undecided}\\\midrule
1&3&729&729&9&717&3\\
1&4&2187&9&0&6&3\\
1&5&6561&9&9&0&0\\\midrule
2&14&729&729&81&639&9\\
2&15&2187&27&0&18&9\\
2&16&6561&27&0&0&27\\
2&17&19683&81&81&0&0\\\bottomrule
\end{array}
\]
For $n=1$ the first failures are the nine lifts of $4\bmod81$. The undecided residues are $205,448,691\bmod729$. The next step leaves only the lifts of $691\bmod729$ and all their children fail at the last precision. For $n=2$ the first failures are $2\bmod9$. First $42\bmod81$ and then $123\bmod243$ remain undecided. The latter class persists for one further step and fails in full at the last step. The accompanying table lists the four residues used at every decision.

For smaller $m$ the exact recurrence of Section~\ref{examples} gives the following ordered pairs of valuations of the difference from one in the even and odd families. The denominator is the same as in the decision procedure.
\[
\begin{array}{c|cccccc}
 n=1,\ m&4&5&6&7&8&9\\\hline
 &(0,0)&(3,1)&(2,2)&(1,2)&(1,1)&(3,3)\\
 m&10&11&12&13&14&15\\\hline
 &(1,1)&(1,1)&(2,3)&(1,-1)&(1,1)&(2,3)
\end{array}
\]
\[
\begin{array}{c|ccccccccc}
 n=2,\ m&3&4&5&6&7&8&9&10&11\\\hline
 &(3,3)&(2,3)&(6,2)&(3,3)&(2,2)&(3,3)&(4,4)&(2,2)&(1,1)
\end{array}
\]
These agree with the same classes, including the first representative at each threshold. The disjoint unions have densities $1/81+1/729$ and $1/9+1/243$, respectively. This proves Theorem~\ref{thD}.\hfill$\square$

\section{Code and reproducibility}
Our Zenodo supplement~\cite{Code} (\href{https://doi.org/10.5281/zenodo.25774925}{10.5281/zenodo.25774925}) contains the code in \texttt{N8/code}.

The accompanying \texttt{verify.py} uses integer and rational
arithmetic in Python 3.9 or later with the standard library.
Run \texttt{python verify.py} with assertions enabled.
It recomputes all four examples in two ways, compares
474 half-block ratios with Lemma~\ref{half}, and checks 804
comparisons in Theorem~\ref{thB} using the recurrence.
Of these, 624 satisfy the valuation criterion. The tests use
every $1\le s\le mp$ and both parities for the triples
$(p,m,I)$ below, with $1\le i\le I$:
\[
\begin{gathered}
 (5,1,3),(5,2,2),(5,3,2),(5,5,2),(5,25,1),(7,1,2),\\
 (7,2,2),(7,7,1),(11,1,2),(13,1,1),(17,1,1),(19,1,1).
\end{gathered}
\]
The preceding tests are independent of the proofs of Theorems~\ref{thA} and~\ref{thB}. In contrast, the two finite enumerations in Theorem~\ref{thD} are part of the proof. Run \texttt{python census.py} alongside \texttt{transverse.py} and \texttt{verify.py}. Here \texttt{transverse.py} performs the truncated products and \texttt{verify.py} supplies the independent recurrence for small multipliers. The program writes \texttt{census.csv}. The first three lines of the displayed counts use $747$ decisions and the final four use $864$. The independent program \texttt{independent.cpp} uses factorial unit parts and inserts the powers of three directly in the polynomial factors. Compiled with \texttt{g++ -O3 -std=c++17 independent.cpp -o recheck}, it reads the CSV in the same directory and compares all $4(747+864)=6444$ residues. In this program $Q\le3^{18}$, so products of two reduced residues are less than $3^{36}<2^{58}$. All computations here use exact CPU arithmetic.

\section*{Provenance statement}
ChatGPT and Codex assisted with mathematical development, literature
searches, drafting, programming and verification. This version has
not been certified by a proof assistant. No claim of exhaustive
human verification or of priority for the counterexamples is made.

\end{document}